\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Determining convex bodies from directly congruent planar shadows},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Sph}{S^2}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\OO}{O}

\title{Determining convex bodies from directly congruent planar shadows}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
We study the recovery of a convex body from its orthogonal planar
shadows when each shadow is known up to an independent planar motion.
In every dimension at least three, congruence of corresponding planar
shadows by orientation-preserving motions determines a convex body up
to translation and point reflection. The three-dimensional argument
continues a matching rotation through symmetric constant-width shadows
by proving that a neighboring Fourier mode has an isolated zero. This
gives a translation or half-turn match in each pencil of planes.
Differentiating the matching relation then forces one spatial sign.
In dimension three the same uniqueness holds for shadow congruences of
either orientation if one odd support part is polynomial. When both
odd parts are polynomial, circle means and third Fourier magnitudes
alone suffice. For two support functions of degree at most a fixed
integer, the discrepancy in these reduced data controls the spatial
Hausdorff error modulo translation and point reflection by a
degree-dependent Lipschitz estimate.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}\label{sec:intro}

An orthogonal shadow gives the support function of a convex body along
the great circle of directions in the projection plane. In geometric
tomography these restrictions determine the body when their positions and
angular coordinates are known. If each shadow is given only as a planar
shape, the translations and rotations used to register the shadows can
vary with the plane. The inverse problem is to determine which spatial
ambiguities survive these independent registrations.

Circle means recover the width function by the classical injectivity
of the Funk transform on even functions, as in
\cite[p.~2]{Golubyatnikov1992}. Golubyatnikov's trichotomy
for directly congruent shadows identifies planes with translation or
half-turn matches and leaves a family of constant-width shadows
\cite[Lemma~1]{Golubyatnikov1992}. His argument for coverage of pencils
uses the continuity of a uniquely specified matching angle
\cite[p.~3]{Golubyatnikov1992}. A noncircular symmetric shadow of
constant width can admit several matching rotations. We show that at
such an ambiguity a neighboring Fourier mode satisfies a strictly
elliptic first-order inequality and has an isolated zero. Two coprime
mode orders then determine the matching rotation on a punctured
neighborhood and select a continuous branch through the center.

Write \(K|P\) for the orthogonal projection of \(K\) onto the linear
plane \(P\). A direct congruence in \(P\) is a map \(v\mapsto b+Rv\)
with \(b\in P\) and \(R\in\SO(P)\).

\begin{theorem}\label{thm:direct}
Let \(K,L\subset\R^3\) be convex bodies. If \(K|P\) and \(L|P\) are
directly congruent for every two-dimensional linear subspace \(P\),
then \(L=a+\epsilon K\) for some \(a\in\R^3\) and
\(\epsilon\in\{1,-1\}\). In particular, every plane admits a match
with this same sign and the planar projection of \(a\).
\end{theorem}

Theorem~\ref{thm:direct} answers Ryabogin's three-dimensional
direct-congruence question recorded in the update to Gardner's
\emph{Geometric Tomography} \cite[Problem~3.2, update, p.~8]{Gardner2006}.
Golubyatnikov's earlier theorem \cite{Golubyatnikov1988} already gives
exact recovery in dimension three without a smoothness hypothesis when
the projections lack rotational symmetry, and his Theorem~1
\cite{Golubyatnikov1992} gives this
conclusion for \(C^2\) support functions when the noncircular
constant-width shadows have trivial rotational stabilizer modulo
translation. His monograph's Theorem~2.1.1, as stated in
\cite[Theorem~1.1 and Section~5]{Myroshnychenko2017}, gives exact
recovery from direct congruences of planar shadows in dimension
\(n\ge3\) under the hypothesis that the shadows have no direct
rigid-motion symmetries. The reproduced statement is formulated for
convex bodies without an explicit differentiability hypothesis.
Myroshnychenko's proof there treats \(C^2\) supports and extends that
asymmetric result to real \(C^2\) functions on the sphere
\cite[Theorem~1.2]{Myroshnychenko2017}. Theorem~\ref{thm:direct}
allows arbitrary convex bodies, including those with symmetric
noncircular shadows of constant width.

\begin{corollary}\label{cor:higher}
Let \(n\ge3\) and let \(K,L\subset\R^n\) be convex bodies.
If \(K|P\) and \(L|P\) are directly congruent for every
two-dimensional linear subspace \(P\), then \(L=a+\epsilon K\)
for some \(a\in\R^n\) and \(\epsilon\in\{1,-1\}\).
\end{corollary}

Ryabogin proved the corresponding result for continuous sphere
functions whose great-circle restrictions are matched by rotations
about a common origin \cite[Theorem~1]{Ryabogin2012}. Mackey gave
a proof for three-dimensional convex bodies containing that origin
in their interiors \cite[Theorem~1]{Mackey2013}. For planar data with
independent translations, Myroshnychenko's Theorem~1.3
\cite{Myroshnychenko2017} gives one spatial sign and translation
if every plane admits an identity or half-turn match modulo
translation. We reach its planar hypothesis from arbitrary direct
matches by first covering pencils and then excluding every remaining
plane. The same theorem combines the three-dimensional conclusions in
Corollary~\ref{cor:higher}. Sbeih \cite{Sbeih2025} obtains
spatial congruence from directly congruent hyperplane shadows
in ambient dimension at least five, with additional hypotheses
on the distinctness and rotational asymmetry of the planar
projections.

For congruences of either orientation, Myroshnychenko and Ryabogin
prove exact recovery up to translation and point reflection when at
least one of the two bodies is a polytope
\cite{MyroshnychenkoRyabogin}. Zhang's examples show
that this conclusion fails for general convex bodies
\cite[Theorem~1.4]{Zhang2018}. We give a separate positive result
in dimension three based on a small set of Fourier data.
A spherical polynomial of degree at most \(D\) is the restriction
to \(\Sph\) of a real polynomial on \(\R^3\) of total degree at
most \(D\). The odd part of \(h_K\) is
\((h_K(u)-h_K(-u))/2\).

Let \(Ah(P)\) be the normalized mean of \(h\) on \(P\cap\Sph\),
and let \(|T_3h|(P)\) be the magnitude of its third Fourier
coefficient with the same normalization. Define
\begin{equation}\label{eq:data-discrepancy}
 \delta(K,L)=\max\{\norm{Ah_K-Ah_L},
                  \norm{|T_3h_K|-|T_3h_L|}\},
\end{equation}
where the suprema are over all planes. Write \(d_H\) for Hausdorff
distance in the space of the two sets, and put
\[
 d_\pm(K,L)=\inf_{\epsilon=\pm1,\,a\in\R^3}d_H(L,a+\epsilon K).
\]
For \(\mathcal G=\SO\) or \(\OO\), the planar discrepancy is
\begin{equation}\label{eq:planar-discrepancy}
 \Delta_{\mathcal G}(K,L)=
 \sup_P \inf_{\substack{Q\in\mathcal G(P)\\ b\in P}}
       d_H(L|P,b+Q(K|P)).
\end{equation}

\begin{theorem}\label{thm:polynomial}
Let \(K,L\subset\R^3\) be convex bodies.
\begin{enumerate}
\item If both odd support parts are spherical polynomials and
  \(\delta(K,L)=0\), then \(L=a+\epsilon K\).
  The same conclusion holds if the corresponding shadows are
  congruent by motions of either orientation and at least one odd
  support part is a spherical polynomial. Here \(a\in\R^3\) and
  \(\epsilon\in\{1,-1\}\).
\item For each integer \(D\ge3\) there is \(C_D<\infty\) such
  that if both full support functions are spherical polynomials
  of degree at most \(D\), then
  \begin{equation}\label{eq:stability}
   d_\pm(K,L)\le C_D\delta(K,L)
       \le C_D\Delta_{\OO}(K,L).
  \end{equation}
  The constant is uniform over the bodies for fixed \(D\).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\small
\caption{Planar data and the corresponding recovery conclusions.}
\label{tab:scope}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.31\textwidth}
 >{\raggedright\arraybackslash}p{.36\textwidth}
 >{\raggedright\arraybackslash}p{.24\textwidth}@{}}
\hline
Data & Hypotheses & Conclusion \\
\hline
Direct congruence & Convex bodies in \(n\ge3\) & Exact recovery \\
Congruence of either orientation & One polynomial odd part in dimension
three & Exact recovery \\
Circle means and third magnitudes & Two polynomial odd parts in
dimension three & Exact recovery \\
Circle means and third magnitudes & Two full supports of degree at most
\(D\) in dimension three & Lipschitz recovery for fixed \(D\) \\
\hline
\end{tabular}
\end{table}

Table~\ref{tab:scope} summarizes recovery up to translation
and point reflection.

For Theorem~\ref{thm:direct}, we first derive a rigidity lemma for
matching rotations that are fixed on an open family of planes.
Where only nontrivial rotations can match, this lemma gives constant
width, and convexity then gives the differentiability needed for phase
selection. The pencil property follows by comparing antipodal normals.
It gives two spatial linear corrections whose residuals have zero
product on the sphere. Differentiating a varying planar match rules out
a change of sign after these corrections.

For Theorem~\ref{thm:polynomial}, the polarization of the squared
third Fourier magnitude is a nonzero function of the frame for any
two nonlinear odd spherical polynomials. The proof uses the complex
null cone to exhibit a nonzero leading Laurent coefficient on a
one-parameter family of frames. Compactness at a fixed degree gives
\eqref{eq:stability}, with the growth of \(C_D\) in \(D\) left open.

\section{Support functions and circle means}\label{sec:means}

\subsection{Planar translations and stabilizers}
A convex body is a compact convex set with nonempty interior. Its
support function is \(h_K(u)=\max_{v\in K}v\cdot u\) on \(\Sph\).
Write \(h_K=e_K+f\) and \(h_L=e_L+g\) for the even and odd
decompositions. The width of \(K\) in direction \(u\) is \(2e_K(u)\).
For \(n\in\Sph\) put \(P_n=n^\perp\) and \(C_n=P_n\cap\Sph\).
In a positively oriented orthonormal frame \(R=(x,y,n)\) write
\[
 u_R(t)=x\cos t+y\sin t,\qquad
 h_m(R)=T_mh(R)=\frac1{2\pi}\int_0^{2\pi}h(u_R(t))e^{-imt}\,dt .
\]
Define \(Ah(n)=T_0h(R)\). A change of the in-plane frame multiplies
\(T_mh\) by a phase of order \(m\) and leaves \(Ah\) unchanged. The
support function of \(K|P_n\) is \(h_K|_{C_n}\) because projection
preserves the dot product with \(u\in P_n\). A translation adds a
first harmonic \(b\cdot u_R(t)\), \(b\in P_n\). If \(Q_\alpha\) is
the physical rotation through \(\alpha\) in the positive frame, then
\[
 h_{b+Q_\alpha(K|P_n)}(u_R(t))
   =h_K(Q_\alpha^{-1}u_R(t))+b\cdot u_R(t)
   =h_K(u_R(t-\alpha))+b\cdot u_R(t).
\]
The corresponding support shift is \(\theta=-\alpha\). An
orientation-reversing isometry acts by \(t\mapsto -t+\theta\)
and adds a first harmonic.
Consequently both types preserve \(Ah\) and \(|T_mh|\) for \(m\ge2\).

We will use Fourier uniqueness for continuous circle functions.
Indeed, the Fej\'er kernels
\(K_N(t)=|\sum_{j=0}^N e^{ijt}|^2/(N+1)\) are nonnegative, have
normalized integral one, and tend uniformly to zero away from every
neighborhood of \(0\) modulo \(2\pi\). The integral follows from
orthogonality and the decay from the geometric series. Uniform
continuity gives uniform convergence of the convolutions to the
original function. The convolution has coefficients
\((1-|m|/(N+1))h_m\) for \(|m|\le N\) and zero otherwise. Hence
the coefficients determine the function and a finite coefficient
sequence gives the corresponding trigonometric polynomial. Reality
gives \(h_{-m}=\overline{h_m}\), while \(u_R(t+\pi)=-u_R(t)\)
gives the expected even and odd Fourier parities.

In a plane \(P=P_n\) the vector giving the first harmonic is
\begin{equation}\label{eq:planar-center}
 b_P(h)=\frac1\pi\int_0^{2\pi}h(u_R(t))u_R(t)\,dt \in P.
\end{equation}
Indeed, the integrals of \(\cos^2 t\) and \(\sin^2 t\) over the
circle equal \(\pi\) and the cross integral is zero.
Consequently the support of \(K|P-b_P(h_K)\) has zero first
harmonic. The vector in \eqref{eq:planar-center} depends only
on the restriction, is equivariant under orthogonal
transformations of \(P\), and increases by \(b\) under
translation by \(b\in P\). The last two assertions follow by
a change of variables in the circle integral and the same
orthogonality computation. Thus the rotations matching two
shadows modulo translations are exactly the rotations matching
their supports after removing the first harmonics.

Here is the resulting description of the ambiguity in an
individual plane. For the shadow of \(K\), set
\[
 \mathcal I=\{m\ge2:T_mh_K(R)\ne0\}.
\]
If \(\mathcal I\) is nonempty and \(d\) is its greatest common
divisor, the rotational stabilizer of the centered support
consists of the \(d\)-th roots of unity. In fact a rotation
with phase \(z\) fixes the centered support if and only if
\(z^m=1\) for every \(m\in\mathcal I\), by Fourier uniqueness.
The greatest common divisor is attained by a finite subset:
start with any element and successively take greatest common
divisors with elements that reduce the current value. Each
strict reduction lowers a positive integer, and when no
reduction is possible the remaining integer divides every
index. B\'ezout's identity then implies \(z^d=1\).
If \(\mathcal I\) is empty, the centered shadow is a disk and
every rotation fixes it. Whenever a matching phase \(z_0\)
exists, every other matching phase is \(z_0\) times an element
of this stabilizer. At a noncircular shadow of constant width
all indices in \(\mathcal I\) are odd. This allows a nontrivial
stabilizer of odd order, including order three.

\subsection{A constant-width example}\label{sec:example}
To see the symmetries and the plane dependence of the
centering in the same example, fix \(u_0\in\Sph\) and take a
body with support \(h(u)=r+(u_0\cdot u)^3\), with \(r\)
sufficiently large. To verify existence, extend the cubic
term homogeneously as
\[
 F_0(X)=\frac{(u_0\cdot X)^3}{|X|^2}\quad (X\ne0),
 \qquad F_0(0)=0 .
\]
The Hessian of \(F_0\) annihilates the radial direction by
degree-one homogeneity, and its tangential quadratic form
on the unit sphere is bounded. The Hessian of \(r|X|\)
is \(r\) times the identity on unit tangential directions
and annihilates the radial direction there. Thus
\(F_0+r|\cdot|\) is convex along lines avoiding the origin
for sufficiently large \(r\), first on the unit sphere by
the Hessian bound and then on each ray by homogeneity of
the Hessian. Along a line through the origin the one-sided
slopes at zero are ordered, since the sum of its values on
opposite unit directions is \(2r\). Hence the extension is
convex on all of \(\R^3\).

A finite convex degree-one homogeneous function \(H\) of
this form is the support of the intersection of the
half-spaces \(\{v:v\cdot u\le H(u)\}\) for \(u\in\Sph\).
Here the intersection is compact and contains the ball of
radius \(r-1>0\) because \(r-1\le H(u)\le r+1\).
For each unit \(u\), differentiability and convexity give
\(H(X)\ge H(u)+\nabla H(u)\cdot(X-u)=\nabla H(u)\cdot X\)
by homogeneity. In particular the vector \(\nabla H(u)\)
belongs to the intersection and attains \(H(u)\), as
required. The even support part is \(r\).

If \(q=|\operatorname{proj}_P u_0|>0\), choose the angle
origin in \(P\) along \(\operatorname{proj}_P u_0\). The
restriction of \(h\) then reads
\[
 r+q^3\cos^3 t=r+\tfrac34q^3\cos t+\tfrac14q^3\cos 3t .
\]
Its centered restriction therefore has exactly the three
rotations of order dividing three. Formula
\eqref{eq:planar-center} yields
\begin{equation}\label{eq:centering-example}
 b_P(h)=\tfrac34 q^2\operatorname{proj}_P u_0 .
\end{equation}
The formula also holds when \(q=0\). On all planes through
\(\R u_0\), these centers equal \(3u_0/4\). If they were the
projections of one spatial vector \(b\), its difference from
\(3u_0/4\) would be perpendicular to every such plane and
hence zero. For a plane with \(0<q<1\), the projection of
\(3u_0/4\) differs from \eqref{eq:centering-example}. One
cannot in general implement the centering by a spatial
translation. In the direct-congruence proof below we compare
the higher Fourier modes across the planes and recover the
spatial linear forms only after obtaining the pencil property.

\subsection{Inverting the circle means}
\begin{lemma}\label{lem:mean}
The great-circle mean \(Ah\) determines the even part of a continuous
real function \(h\) on \(\Sph\).
\end{lemma}

\begin{proof}
Let \(\sigma\) be normalized surface area. For \(0<a<1\), average
over the band \(|n\cdot u|<a\) with density \(1/a\) relative to
\(\sigma\). By symmetry in \(n,u\) this averaging operator is
self-adjoint for integration against \(\sigma\). In coordinates
\(u=s n+\sqrt{1-s^2}u_R(t)\) one has
\(d\sigma=ds\,dt/(4\pi)\). In fact the two coordinate tangents
are
\[
 n-\frac{s}{\sqrt{1-s^2}}u_R(t)
 \quad\text{and}\quad
 \sqrt{1-s^2}\,u_R'(t).
\]
They are orthogonal and have reciprocal lengths, so the area
factor in these coordinates is one. The band average can now be
written as the average over \(-a<s<a\) of the means over the
latitude circles. As \(a\downarrow0\), every latitude point
approaches the corresponding point \(u_R(t)\) uniformly in the
frame and in \(t\). Uniform continuity gives uniform convergence
of the band averages to \(A\). Passing to the limit in the
self-adjointness identity gives the same identity for \(A\).

For a unit vector \(w\) and an integer \(k\ge0\), projecting \(w\) to
the circle plane and integrating \(\cos^{2k}t\) gives
\begin{equation}\label{eq:moment}
 A[(w\cdot\,\cdot\,)^{2k}](u)
 =4^{-k}\binom{2k}{k}\bigl(1-(w\cdot u)^2\bigr)^k .
\end{equation}
If \(h\) is even and \(Ah=0\), self-adjointness and
\eqref{eq:moment} give \(\int h(u)(1-(w\cdot u)^2)^k\,d\sigma(u)=0\).
For fixed \(w\), write \(M_j=\int h(u)(w\cdot u)^{2j}\,d\sigma(u)\).
The binomial expansion gives
\(\sum_{j=0}^k(-1)^j\binom{k}{j}M_j=0\). At \(k=0\) it gives
\(M_0=0\), and whenever the lower moments vanish it gives
\((-1)^k M_k=0\). This proves vanishing for every \(k\).
The law of \(w\cdot u\) under \(\sigma\) is uniform on
\([-1,1]\), by the same latitude coordinates. Thus
\((2k+1)(w\cdot u)^{2k}\) are probability densities. They concentrate on
arbitrarily small caps about \(\pm w\), since \(|w\cdot u|\le\rho<1\)
on the complement and \((2k+1)\rho^{2k}\to0\). The values of
\(h\) in the two caps are uniformly close to \(h(w)\) for small
caps, by continuity and evenness. Hence the integrals against the
probability densities tend to \(h(w)\). These integrals are zero,
so \(h(w)=0\).
The operator annihilates odd functions, which proves the claim.
\end{proof}

We also use
\begin{equation}\label{eq:hausdorff}
 d_H(M,N)=\norm{h_M-h_N}
\end{equation}
for compact convex sets in the same Euclidean space. If \(p\notin M\)
and \(q\) is a nearest point in \(M\), minimization along the segment
from \(q\) to \(v\in M\) gives \((p-q)\cdot(v-q)\le0\).
Thus \((p-q)/|p-q|\) strictly separates \(p\) from \(M\).
It follows that pointwise support comparison is equivalent to
containment. For the unit ball \(B\), \(h_{M+rB}=h_M+r\), so the
least \(r\) for which \(M\subseteq N+rB\) and \(N\subseteq M+rB\)
is the right side of \eqref{eq:hausdorff}. This also proves
uniqueness of a body from its support function.

\section{Fixed matching rotations}\label{sec:fixed}

Assume the direct-congruence hypothesis. By Lemma~\ref{lem:mean},
\(e_K=e_L=e\). For \(s\in\{1,-1\}\) let
\[
 A_s=\{n\in\Sph:(g-sf)|_{C_n}\text{ is a first harmonic}\},
 \qquad U=\Sph\setminus(A_+\cup A_-).
\]
The notation \(A_+,A_-\) means \(A_1,A_{-1}\). On \(A_s\), equality
of the even parts gives a match by a translation if \(s=1\), or by a
half-turn and a translation if \(s=-1\). More generally \(z=e^{i\theta}\)
matches the odd parts modulo a first harmonic precisely when
\begin{equation}\label{eq:phase}
 g_m=z^m f_m\qquad (m\ge3,\ m\text{ odd}).
\end{equation}
The support shift \(t\mapsto t+\theta\) corresponds to physical
rotation through \(-\theta\). The equations are invariant under a
rotation of the in-plane frame. They show that \(A_s\) is closed, using a smooth
local section of frames.

Let \(e_j\) be the standard coordinate vectors, \(J_jv=e_j\times v\),
and \(X_j\) the vector field differentiating \(R\exp(sJ_j)\) at
\(s=0\). Write \(X_\pm=X_1\pm iX_2\). The first two variations of
\(u_R(t)\) are \(n\sin t\) and \(-n\cos t\). The third shifts \(t\).
Substitution under the integral gives
\begin{equation}\label{eq:frame}
\begin{gathered}
 X_+h_m=-X_-h_{m-2},\qquad X_-h_m=-X_+h_{m+2},\\
 X_3h_m=im h_m,\qquad [X_+,X_-]=-2iX_3 .
\end{gathered}
\end{equation}
In fact \(\sin t-i\cos t=-ie^{it}\) and
\(\sin t+i\cos t=ie^{-it}\) give the mode shifts. The matrix fields
\(RJ_1,RJ_2\) have bracket \(R[J_1,J_2]=RJ_3\), giving the last
identity.

For continuous \(h\) the differentiated identities hold in
distributions. The flows preserve the volume induced by the
Euclidean matrix norm, so differentiation against a compactly
supported smooth test function transfers \(X_j\) to the test
function with a minus sign. For a smooth approximation use
\[
 h^{(N)}(u)=(N+1)\int_{\Sph} h(v)
              \left(\frac{1+u\cdot v}{2}\right)^N\,d\sigma(v).
\]
These spherical polynomials converge uniformly by uniform
continuity, because the kernel has integral one and decays uniformly
off any fixed cap around \(u\). The normalization follows from
the uniform law of \(u\cdot v\) on \([-1,1]\). Their frame
coefficients converge uniformly, so pairing with test functions
passes the identities to the limit. The bracket acts on
distributions by the same rule applied twice.

\begin{lemma}\label{lem:fixed}
If a fixed \(z\ne\pm1\) satisfies \eqref{eq:phase} over an open set
\(V\) of normals, then \(V\subseteq A_+\cup A_-\).
\end{lemma}

\begin{proof}
For odd \(m\ge5\) all three indices \(m,m-2,m+2\) are covered by
\eqref{eq:phase}. Substituting in \eqref{eq:frame} gives
\[
 (z^m-z^{m-2})X_+f_m=(z^m-z^{m+2})X_-f_m=0
\]
on the open set of frames over \(V\). The factors in parentheses
are nonzero. The bracket gives \(2mf_m=0\) in distributions and
then pointwise by continuity. The same modes of \(g\) vanish. By
Fourier uniqueness both restrictions have only the modes
\(\pm1,\pm3\).

For \(h=f,g\), the homogeneous extension
\(H(X)=|X|^3h(X/|X|)\) is a cubic on each punctured plane with
normal in \(V\). Indeed the positive modes times \(|X|^3\) in
plane coordinates \((a,b)\) are \((a+ib)(a^2+b^2)\) and
\((a+ib)^3\), and the negative modes are their conjugates.
The union \(\Omega\) of these punctured planes is open. For
\(X\in\Omega\), project a normal in \(V\) perpendicular to \(X\)
onto \((X')^\perp\) and normalize for \(X'\) near \(X\).
The union is connected because the punctured planes are connected
and intersect pairwise.

Fix \(X\in\Omega\). The directions \(v\) with \(X\times v\ne0\)
and \((X\times v)/|X\times v|\in V\) form a nonempty open set.
Choose three independent such directions \(v_1,v_2,v_3\).
For a sufficiently small box about \(X\) in these coordinates,
the vector \(Y\times v_i\), normalized to unit length, is in
\(V\) for all \(Y\) in the box and every \(i\). Thus each
line segment through \(Y\) parallel to \(v_i\) lies in a plane
with normal in \(V\). The restriction to the segment is
polynomial of degree at most three in the line parameter.

Choose four distinct nodes \(\tau_0,\ldots,\tau_3\) in
the coordinate interval of the box. Let
\[
 L_j(s)=\prod_{i\ne j}\frac{s-\tau_i}{\tau_j-\tau_i}
 \qquad (0\le j\le3)
\]
be the corresponding Lagrange polynomials. Interpolating
successively in the three coordinates of \(Y=X+\sum_i s_i v_i\)
gives the expression
\begin{equation}\label{eq:interpolation}
 H(Y)=\sum_{a,b,c=0}^3
 H(X+\tau_a v_1+\tau_b v_2+\tau_c v_3)
 L_a(s_1)L_b(s_2)L_c(s_3).
\end{equation}
This expression is a polynomial in \(Y\), since the coordinates
of \(Y-X\) are linear. To bound the total degree, suppose the
polynomial has total degree \(j>3\), with homogeneous top
part \(P_j\). On every eligible line \(X+sv\) through \(X\),
the coefficient of \(s^j\) in the expression is \(P_j(v)\).
The original restriction is cubic, so \(P_j(v)=0\) on the
nonempty open set of eligible directions. Polynomial uniqueness
on open sets follows by applying univariate uniqueness in each
variable, giving a contradiction. For \(t\) near one and
\(Y,tY\) in the box, \(H(tY)=t^3H(Y)\). The coefficient of
each power of \(t\) of degree less than three is therefore
zero for \(Y\) in the interior of the box. This gives a
homogeneous cubic in the original coordinates. The polynomials
of overlapping boxes agree on an open set. Connectedness
of \(\Omega\) then gives a single real homogeneous cubic for
each \(h\), denoted by \(P_f,P_g\).

In coordinates in a fixed frame over \(V\), use the complex
bilinear dot product and put
\begin{equation}\label{eq:null}
 W(w)=(1-w^2,-i(1+w^2),2w),\qquad w\in\C .
\end{equation}
The first identity \(W\cdot W=0\) follows because the sum of
the squares of the first two coordinates is \(-4w^2\).
Also, \(|1-w^2|^2+|1+w^2|^2=2+2|w|^4\), so
\(W\cdot\overline W=2(1+|w|^2)^2\).
The null equation asserts that the real and imaginary parts
are orthogonal and have equal length, and the latter identity
gives their length. Thus
\(W(w)/(1+|w|^2)=x(w)-iy(w)\) for a real orthonormal pair
with normal in \(V\) near \(w=0\).
For a homogeneous cubic \(P\), expanding
\[
 u_R(t)=\tfrac12\bigl((x-iy)e^{it}+(x+iy)e^{-it}\bigr)
\]
gives \(T_3P=2^{-3}P(x-iy)\). The matching equation therefore
gives \(P_g(W(w))=z^3P_f(W(w))\) near zero, hence for all \(w\)
by polynomial uniqueness. Every null vector \(Z\) with
\(Z_1+iZ_2\ne0\) is a multiple of \(W(w)\), by scaling
\(Z_1+iZ_2\) to \(2\) and taking \(w=Z_3/2\) in the scaled
vector. The remaining null line is reached by limits of scalar
multiples of \(W(w)/w^2\) as \(|w|\to\infty\). Homogeneity and
continuity extend the polynomial relation to the full null cone.
Since the cubics are real, conjugating the relation at
\(\overline Z\) gives the same relation with \(\overline z^3\).
Either the third modes vanish throughout \(V\), or \(z^3\) is
real and equals a sign. In both cases one sign works throughout
\(V\) in \eqref{eq:phase}.
\end{proof}

\begin{proposition}\label{prop:width}
For every \(n\in U\), \(e|_{C_n}\) is constant.
\end{proposition}

\begin{proof}
This is the constant-width alternative of Golubyatnikov's
Lemma~1 \cite{Golubyatnikov1992}. His Lemma~2 uses an angle fixed
on an open family of planes to derive constant width there.
We use Lemma~\ref{lem:fixed} to obtain the alternative from
matching equations for the odd parts.
If \(e|_{C_n}\) is nonconstant at such a normal, some even
coefficient of order \(j\ge2\) is nonzero on a neighborhood in
\(U\). A full support match there has \(z^j=1\), since the even
parts coincide. The finitely many roots give relatively closed
sets of validity for the odd part by \eqref{eq:phase} and cover
the neighborhood. One has interior, since finitely many open
dense sets have dense intersection. The root in that interior
is different from \(\pm1\) by the definition of \(U\), contrary
to Lemma~\ref{lem:fixed}.
\end{proof}

\section{Continuation of matching rotations}\label{sec:continuation}

\begin{lemma}\label{lem:regular}
The odd parts \(f,g\) are \(C^1\) on the union of the circles
\(C_n\) for \(n\in U\). They are \(C^1\) on all of \(\Sph\) if
\(e\) is constant on \(\Sph\).
\end{lemma}

\begin{proof}
The constant restrictions given by Proposition~\ref{prop:width}
have a common value \(r\), since any two great circles intersect.
Their union is open by the projection-of-normals argument in the
proof of Lemma~\ref{lem:fixed}. On the corresponding open cone,
the homogeneous support satisfies
\[
 H_K(X)+H_K(-X)=2r|X|,\qquad H_K(X)=\max_{v\in K}v\cdot X .
\]
At \(X\) choose maximizing vectors \(a\in K\) and \(b\in-K\)
for the summands, both written as supports evaluated at \(X\).
The sum \(a+b\) is a supporting slope for the differentiable
sum of the supports. Taking increments in opposite directions
shows \(a+b=2rX/|X|\). Fixing \(b\) makes \(a\) unique.
By compactness and uniqueness, maximizing vectors \(a_{X+v}\)
converge to \(a\) as \(v\to0\). The increment of \(H_K\)
lies between \(a\cdot v\) and \(a_{X+v}\cdot v\), which proves
continuous differentiability. The same argument applies to
\(L\). If \(e\) is constant on the sphere, the argument applies
on \(\R^3\setminus\{0\}\).
\end{proof}

\begin{lemma}\label{lem:selection}
There is a \(C^1\) map \(z:U\to\{w\in\C:|w|=1,\ w\ne\pm1\}\)
satisfying \eqref{eq:phase} and \(z(-n)=\overline{z(n)}\).
Every local continuous choice of a matching phase agrees with
this map where it is defined.
\end{lemma}

\begin{proof}
Fix \(n_0\in U\). Some odd \(m\ge3\) has \(f_m(n_0)\ne0\),
since otherwise both odd restrictions would be first harmonics
by \eqref{eq:phase} and Fourier uniqueness. The coefficients are
\(C^1\) over \(U\) by Lemma~\ref{lem:regular} and differentiation
under the circle integral. On a small disk about \(n_0\), the
frame-independent ratio \(g_m/f_m\) has modulus one and admits
a \(C^1\) argument. Its \(m\) roots give \(C^1\) candidates
\(z_j=e^{i\theta_j}\) with real local angles \(\theta_j\).
For each \(j\) let \(E_j\) be the set where \(z_j\) satisfies
all of \eqref{eq:phase}. The sets \(E_j\) are relatively closed
and cover the disk. The union of their interiors is dense, as
its complement is contained in the finite union of their
boundaries, which are closed with empty interior.

If only one candidate works at \(n_0\), the other closed sets
omit a neighborhood of \(n_0\) and the selection there is
unique. Suppose several candidates work at \(n_0\). The ratio
of two distinct ones has order \(d>1\) dividing the odd integer
\(m\). For each nonzero \(f_k(n_0)\) with odd \(k\ge3\),
\eqref{eq:phase} gives \(d\mid k\). Thus \(f_{m+2}\) and
\(f_{m+4}\) both vanish at \(n_0\), as \(d\) divides neither
\(2\) nor \(4\).

Set \(r=m+2\). On an interior where a candidate \(z=e^{i\theta}\)
works, differentiate \eqref{eq:phase} using \eqref{eq:frame}.
Combining the equations at indices \(r,r-2\) for \(X_+\) and
at \(r,r+2\) for \(X_-\) gives
\begin{equation}\label{eq:product-rule}
\begin{aligned}
 (1-z^{-2})X_+f_r
 &=-i\bigl(r f_r X_+\theta+(r-2)z^{-2}f_{r-2}X_-\theta\bigr),\\
 (1-z^2)X_-f_r
 &=-i\bigl(r f_r X_-\theta+(r+2)z^2 f_{r+2}X_+\theta\bigr).
\end{aligned}
\end{equation}
For the first line one has
\[
\begin{split}
 z^r X_+f_r+ir z^r f_r X_+\theta
 &=X_+g_r=-X_-g_{r-2}\\
 &=-z^{r-2}X_-f_{r-2}
    -i(r-2)z^{r-2}f_{r-2}X_-\theta .
\end{split}
\]
Substitute \(X_-f_{r-2}=-X_+f_r\) and divide by \(z^r\).
For the second line, \(X_-g_r=-X_+g_{r+2}\) gives
\[
\begin{split}
 z^r X_-f_r+ir z^r f_r X_-\theta
 &=-z^{r+2}X_+f_{r+2}
    -i(r+2)z^{r+2}f_{r+2}X_+\theta .
\end{split}
\]
Substitute \(X_+f_{r+2}=-X_-f_r\) and divide by \(z^r\).
Define \(a=r|f_r|\), \(b=(r-2)|f_{r-2}|\), and
\(c=(r+2)|f_{r+2}|\). At \(n_0\) one has \(a=c=0<b\), so
we can impose \(a+c\le b/4\) throughout a smaller disk, on all
frames. There \(|1-z^2|=|1-z^{-2}|>0\), and
\(|X_+\theta|=|X_-\theta|\) because \(\theta\) is real. In
\eqref{eq:product-rule} the left side of the second line in
modulus is at most \((a+c)|X_+\theta|\), and the left side of
the first line is at least \((b-a)|X_+\theta|\). It follows
that
\[
 |1-z^2||X_-f_r|
 \le \frac{a+c}{b-a}|1-z^{-2}||X_+f_r|
 \le \tfrac13 |1-z^{-2}||X_+f_r| .
\]
The positive factor cancels on each validity interior.
The resulting inequality involves the coefficient \(f_r\)
alone. By density of the validity interiors and continuity,
\begin{equation}\label{eq:strict}
 |X_-f_r|\le\tfrac13|X_+f_r|
\end{equation}
on every frame over the disk.

Rotate coordinates to put \(n_0\) at the north pole and write
\[
 n(s,t)=\frac{(2s,2t,1-s^2-t^2)}{1+s^2+t^2},\qquad
 \lambda=\frac{2}{1+s^2+t^2}.
\]
Direct differentiation shows that \(n_s,n_t\) are orthogonal
and have length \(\lambda\), and that \(x=n_s/\lambda\),
\(y=n_t/\lambda\) give the positive frame \(R=(x,y,n)\).
Set \(w=s+it\) and \(J(w)=f_r(R(w))\). The projected
fields \(X_1,X_2\) move the normal in directions \(-y,x\).
On the section they differ from the lifts of
\(-\lambda^{-1}\partial_t,\lambda^{-1}\partial_s\) by
\(a_1X_3,a_2X_3\), respectively, where
\(a_1=\lambda^{-1}y\cdot x_t\) and
\(a_2=-\lambda^{-1}y\cdot x_s\).
These coefficients follow by comparing the \(y\)-components of
the variations of \(x\), using \(X_1x=0,\ X_2x=-n,\ X_3x=y\).
With \(\partial_w=(\partial_s-i\partial_t)/2\) and
\(\partial_{\bar w}=(\partial_s+i\partial_t)/2\),
\eqref{eq:frame} gives
\begin{equation}\label{eq:coordinates}
\begin{aligned}
 X_+f_r&=(2i/\lambda)\partial_{\bar w}J+ir(a_1+ia_2)J,\\
 X_-f_r&=(-2i/\lambda)\partial_wJ+ir(a_1-ia_2)J .
\end{aligned}
\end{equation}
On a smaller closed disk the chart coefficients are bounded and
\(\lambda>0\). For \(H=\overline J\), inequalities
\eqref{eq:strict} and \eqref{eq:coordinates} first give
\[
 |J_w|\le \tfrac13|J_{\bar w}|
        +\tfrac{2r\lambda}{3}|a_1+ia_2|\,|J| .
\]
Indeed the two connection terms in \eqref{eq:coordinates}
have equal modulus. Moving the lower-order term from \(X_-\)
to the upper bound and applying the triangle inequality to
\(X_+\) gives the factor \(1+1/3\) before multiplying by
\(\lambda/2\). Complex conjugation interchanges
\(\partial_w\) and \(\partial_{\bar w}\), so this yields
\begin{equation}\label{eq:beltrami}
 |H_{\bar w}|\le \kappa |H_w|+C|H|,\qquad \kappa=\tfrac13 .
\end{equation}

The Bers--Nirenberg factorization
\cite[Theorem~3.1 and (3.6)--(3.8)]{Alessandrini2012} applies
on a disk to a \(W^{1,\tau}\) solution with \(\tau>2\) of
\[
 H_{\bar w}=\mu H_w+\nu\overline{H_w}+\alpha H+\beta\bar H,
 \qquad |\mu|+|\nu|\le\kappa<1,\qquad
 \alpha,\beta\in L^\tau,
\]
where the coefficients are measurable and the equation holds
almost everywhere. To obtain this form, put \(p=H_w,\ q=H_{\bar w}\).
Let \(q_0\) be \(q\) truncated radially to the disk of radius
\(\kappa|p|\), so \(|q-q_0|\le C|H|\).
Then \(H_{\bar w}=\mu H_w+\alpha H\), with \(\mu=q_0/p\)
and \(\alpha=(q-q_0)/H\) off their respective zero denominators,
and zero there. These are measurable with \(|\mu|\le\kappa\)
and \(|\alpha|\le C\), with \(\nu=\beta=0\).
Thus \(\alpha\in L^\tau\) for any finite \(\tau>2\), and
\(H\in W^{1,\tau}\) since it is \(C^1\) on a neighborhood of
the closed disk.
The factorization is a continuous nonvanishing exponential
times a holomorphic function composed with a quasiconformal
homeomorphism. By continuity the equality holds pointwise.
The holomorphic zero theorem shows that \(H\) either vanishes
identically on the disk or has an isolated zero at \(n_0\).

In the identically zero case \(f_r\) and its frame derivatives
vanish on the lifted disk. On a subdisk in a validity interior
the first equation of \eqref{eq:product-rule}, with
\(f_{r-2}=f_m\ne0\), forces \(X_-\theta=0\).
Because \(\theta\) is real and the two projected directions are
independent, its differential is zero there. The candidate is
thus constant on the subdisk, contradicting Lemma~\ref{lem:fixed}.
It follows that \(f_{m+2}\) is nonzero on a punctured disk about
\(n_0\).

On that punctured disk two matching phases must have ratio
with both its \(m\)-th and its \((m+2)\)-nd powers equal to
one. Since \(m\) is odd, the exponents are coprime and the
phase is unique. The finitely many closed validity sets
partition the punctured disk, so each is also relatively open.
Connectedness gives a single candidate there and closedness
extends it across \(n_0\). Any continuous choice agrees there
by uniqueness away from the center and continuity. This gives a
unique continuous germ at every point, and the \(C^1\) choices
therefore agree on overlaps. The frame reversal
\((x,y,n)\mapsto(x,-y,-n)\) sends \(t\) to \(-t\) and conjugates
the phases. Uniqueness of the local choice gives the claimed
antipodal identity.
\end{proof}

\section{From planar matches to a spatial relation}\label{sec:global}

\subsection{Pencils and spatial linear forms}
\begin{lemma}\label{lem:pencil}
Under the hypotheses of Theorem~\ref{thm:direct}, every pencil
of planes through a line contains a plane with normal in
\(A_+\cup A_-\).
\end{lemma}
\begin{proof}
We use Golubyatnikov's antipodal argument
\cite[p.~3, between Lemmas~2 and~3]{Golubyatnikov1992}
with the continuous branch supplied by
Lemma~\ref{lem:selection}.
For a line \(\ell=\R u\), the pencil of planes containing
\(\ell\) has normals on the great circle \(n\perp u\). If that
circle lay in \(U\), its continuous phase image would lie in a
single open semicircle of the unit circle with \(\pm1\) removed.
Lemma~\ref{lem:selection} puts the phases at antipodal normals
in opposite semicircles, a contradiction. Thus the great
circle meets \(A_+\cup A_-\).
\end{proof}

\begin{lemma}\label{lem:spatial-forms}
Under the hypotheses of Theorem~\ref{thm:direct}, either the
spatial conclusion already holds, or there are linear corrections
to \(f,g\) giving odd functions \(F,G\) with
\((G-F)(G+F)=0\) on \(\Sph\) and the same matching equations
\eqref{eq:phase}.
\end{lemma}
\begin{proof}
First suppose \(A_s\) spans \(\R^3\). Following Golubyatnikov's
Lemma~3 \cite{Golubyatnikov1992}, choose independent
\(n_1,n_2,n_3\in A_s\). The planar linear forms for \(g-sf\)
on the first two planes agree on their intersection. They
therefore give one linear form on their sum \(\R^3\).
Its value on \(v_1+v_2\) is the sum of their values on \(v_1,v_2\),
independent of the decomposition. On the third plane the
difference from this form vanishes on the two distinct lines
of intersection with the first two planes, so it vanishes
on the entire third plane. Every other normal in \(A_s\) is
independent with some pair of the chosen three. The same
argument gives the spatial form on every plane with normal
in \(A_s\).

If \(e\) is nonconstant on \(\Sph\), the open set \(N_e\) of
normals with nonconstant \(e|_{C_n}\) meets every pencil.
Indeed, if all planes containing \(\R u\) had constant
restrictions, a plane containing \(u\) and any \(v\in\Sph\)
would give \(e(v)=e(u)\). The set \(N_e\) is open by continuity
of the even coefficients and lies in \(A_+\cup A_-\) by
Proposition~\ref{prop:width}. If either \(A_s\) fails to span
\(\R^3\), its complement is dense in \(N_e\), because a proper
linear subspace has empty interior on the sphere. The other
closed sign set contains \(N_e\) and spans \(\R^3\). Its
spatial form applies at every \(u\) by the pencil property
of \(N_e\). This yields \(g+sf\) spatially linear and proves
the desired spatial relation in that case.

If \(e\) is constant on \(\Sph\), \(f,g\) are \(C^1\) by
Lemma~\ref{lem:regular}. When \(A_s\) spans a two-dimensional
space, all its planes contain the common perpendicular line.
At a unit vector \(u\) on this line take the derivative of
\(X\mapsto |X|(g-sf)(X/|X|)\). Its restriction to every
plane with normal in \(A_s\) is the given planar linear
form, since the homogeneous extension equals that form
on the plane. If the span is one-dimensional there is just
one plane and its form extends linearly. For an empty set
use the zero form. The case of a two-dimensional span
uses the common-line derivative, as in the setting of
\cite[Lemma~4]{Golubyatnikov1992}. Here constant width
provides the differentiability through Lemma~\ref{lem:regular}.

In the remaining cases there are thus spatial forms
\(b_+\cdot u\) and \(b_-\cdot u\) for the respective sign
sets. Lemma~\ref{lem:pencil} gives
\((g-f-b_+\cdot u)(g+f-b_-\cdot u)=0\) at every \(u\).
Set
\begin{equation}\label{eq:rebasing}
 F=f+\tfrac12(b_+-b_-)\cdot u,\qquad
 G=g-\tfrac12(b_++b_-)\cdot u .
\end{equation}
Then \((G-F)(G+F)=0\) on \(\Sph\). These linear corrections
preserve \(A_s,U\) and all the matching equations
\eqref{eq:phase}. This simultaneous normalization is the one used
in \cite[proof of Lemma~4.3]{Myroshnychenko2017}, here obtained
from pencil coverage.
\end{proof}

\subsection{The product condition}\label{sec:product}

In Golubyatnikov's proof under rotational asymmetry
\cite[Lemmas~5--6 and pp.~3--5]{Golubyatnikov1992}, selecting a plane
with an irrational matching angle compares the two sign regions along
dense orbits. Here we use the differentiated matching equation on
the \(C^1\) branch from Lemma~\ref{lem:selection} to exclude mixed
signs without any asymmetry hypothesis.

\begin{lemma}\label{lem:product}
For the corrected odd parts in \eqref{eq:rebasing}, the identity
\((G-F)(G+F)=0\) on \(\Sph\) implies \(U=\varnothing\).
\end{lemma}

\begin{proof}
Suppose \(U\ne\varnothing\). On a disk in \(U\), the map in
Lemma~\ref{lem:selection} has a real \(C^1\) angle \(\theta\).
By Lemma~\ref{lem:fixed}, \(\theta\) is nonconstant on every
subdisk. Its differential is nonzero somewhere, since a
\(C^1\) function with zero differential on a coordinate disk
is constant along each segment. In an open set where the
differential is nonzero, restriction to a coordinate line
shows that the angle takes an interval of values. Choose a
normal there with \(\theta/(2\pi)\) irrational. At a frame
over that normal write the restrictions as \(F(t),G(t)\).
On nearby frames, Fourier uniqueness gives
\begin{equation}\label{eq:local-match}
 G(t)=F(t+\theta)+l(t),
\end{equation}
where \(l\) is a first harmonic. Its coefficients are \(C^1\)
in the frame, by integration of the \(C^1\) residual.

We first show that \(F\) is a first harmonic on no open
interval of the chosen circle. Wherever \(F\ne0\), the product
condition makes \(G/F\) locally a constant sign. If \(F\)
is a first harmonic on an interval and vanishes identically
there, so does \(G\). At a zero of a nontrivial first harmonic
one has \(F'\ne0\), so continuity of \(G'\) makes the signs
on the two sides agree. Thus wherever \(F\) is locally a first
harmonic, \(G\) is too. Exchanging \(F,G\) gives equality of the
two open loci. By \eqref{eq:local-match} this common locus is
invariant under the irrational rotation by \(\theta\).
Every orbit of this rotation is dense: partitioning the circle
into arbitrarily short arcs yields a nonzero integer multiple
of \(\theta\) arbitrarily close to zero by the pigeonhole
principle, and steps by this angle approximate every point.
A nonempty invariant open locus must consequently be the whole
circle. Then the functions \(F\cos t-F'\sin t\) and
\(F\sin t+F'\cos t\) are locally constant everywhere and
hence constant. This makes \(F\) and \(G\) first harmonics,
contrary to \(n\in U\).

The sets \(S_s=\{t:F(t)\ne0,\ G(t)=sF(t)\}\) for \(s=\pm1\)
are open and antipodally invariant. Their union is dense
because \(F\) has no interval of zeros. Both sets are nonempty,
since otherwise continuity gives \(G=sF\) on the whole circle
for one sign, contradicting \(n\in U\).
At the chosen frame put
\[
\begin{gathered}
 v(t)=(\cos t,\sin t),\qquad a(t)=(\sin t,-\cos t),\\
 \Theta=(X_1\theta,X_2\theta),\qquad M(t)=(X_1l(t),X_2l(t)),\\
 A_0(t)=v(t)\cdot\Theta,\qquad H_0(t)=v(t)\cdot M(t),\qquad
 J_0(t)=v(t+\theta)\cdot M(t).
\end{gathered}
\]
The vector \(\Theta\) is nonzero by the choice of normal and
independence of the projected fields. Both coordinates of
\(M\) are first harmonics. Write \(F_n,G_n\) for spherical
derivatives in the tangent direction \(n\) at \(u_R(t)\).
Differentiating \eqref{eq:local-match} gives
\begin{equation}\label{eq:vector-differentiation}
 a(t)G_n(t)=a(t+\theta)F_n(t+\theta)+\Theta F'(t+\theta)+M(t).
\end{equation}
Taking dot products with \(v(t)\) and \(v(t+\theta)\)
in turn gives
\[
\begin{aligned}
 \sin\theta\, F_n(t+\theta)&=-A_0(t)F'(t+\theta)-H_0(t),\\
 -\sin\theta\, G_n(t)&=A_0(t+\theta)F'(t+\theta)+J_0(t).
\end{aligned}
\]
For \(t\in S_s\), the sign is also locally constant on the
sphere where \(F\ne0\). Thus \(G_n(t)=sF_n(t)\) and
\(F'(t+\theta)=sF'(t)-l'(t)\). The first scalar equation
at \(t-\theta\) gives
\(-\sin\theta\,G_n(t)=sA_0(t-\theta)F'(t)+sH_0(t-\theta)\).
The second scalar equation at \(t\) expresses this same
quantity as \(A_0(t+\theta)(sF'(t)-l'(t))+J_0(t)\).
Equating the two expressions gives
\begin{equation}\label{eq:division}
\begin{aligned}
 sD(t)F'(t)&=N_s(t) && (t\in S_s),\\
 D(t)&=A_0(t-\theta)-A_0(t+\theta)\\
     &=2\sin\theta\,(\Theta_1\sin t-\Theta_2\cos t),\\
 N_s(t)&=J_0(t)-sH_0(t-\theta)-A_0(t+\theta)l'(t).
\end{aligned}
\end{equation}
In particular \(D\) is a nonzero first harmonic and \(N_s\)
has only modes \(0,\pm2\). By density, one zero of \(D\)
belongs to \(\overline S_s\) for at least one sign \(s\).
Equation \eqref{eq:division} makes \(N_s\) vanish there.
Shift the angle origin to write \(D\) as a nonzero multiple
of \(\cos t\) with that zero at \(\pi/2\). Writing
\(N_s=\alpha+\beta\cos 2t+\gamma\sin 2t\) gives
\(\alpha=\beta\), hence
\(N_s=2\cos t(\beta\cos t+\gamma\sin t)\).
It follows that \(F'=D_s\) on \(S_s\) for a first harmonic
\(D_s\), including at the zeros of \(D\) by continuity.
The harmonic \(D_s\) is nonzero. Otherwise \(F\) would be
constant on every component of \(S_s\) and vanish at its
endpoint, since a point with \(F\ne0\) has a neighborhood of
constant sign. Such endpoints exist because \(S_{-s}\) is
nonempty. This contradicts \(F\ne0\) on \(S_s\).

At a point of \(\overline S_s\cap\overline S_{-s}\),
continuity of \(G'=sF'\) and \(G'=-sF'\) from the two sets
forces \(F'=0\). The intersection lies in the two antipodal
zeros of \(D_s\). The two relative closures on each
complementary open semicircle are disjoint and cover that
semicircle. By connectedness only one sign can occur there.
Antipodal invariance forces the same sign on both
semicircles, contradicting nonemptiness of the other open
sign set.
\end{proof}

\subsection{Completion of the proof}
\begin{proof}[Proof of Theorem~\ref{thm:direct}]
If Lemma~\ref{lem:spatial-forms} gives the spatial relation,
the theorem follows by projection. In the product case
Lemma~\ref{lem:product} gives \(U=\varnothing\). This establishes
the hypothesis of Myroshnychenko's global sign theorem
\cite[Theorem~1.3]{Myroshnychenko2017}. To see the conclusion
directly, observe that on each circle at least one of
\(G-F,G+F\) is a first harmonic. If that harmonic
is nonzero, its zero set has just two points, so the other
factor vanishes on the whole circle by the product identity
and continuity. Thus one factor vanishes identically on every
circle. If each factor were nonzero at some point of the
sphere, a great circle through the two points would contradict
this property. Hence \(G=F\) or \(G=-F\) globally.
Restoring the linear forms and the common even part gives
\(h_L(u)=h_K(\epsilon u)+a\cdot u\) for a single sign
\(\epsilon\) and vector \(a\). Support uniqueness proves
the theorem. Projecting the spatial relation gives the same sign
in every plane.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:higher}]
For \(n=3\) this is Theorem~\ref{thm:direct}. For \(n>3\),
fix a three-dimensional linear subspace \(E\).
For every plane \(P\subset E\), orthogonal projection onto
\(P\) after projection onto \(E\) is projection onto \(P\).
Thus Theorem~\ref{thm:direct} applies in \(E\) and gives
\(L|E=a_E+\epsilon_E(K|E)\). On the unit sphere of \(E\)
the original supports satisfy
\(h_L(u)=h_K(\epsilon_E u)+a_E\cdot u\).
They are continuous on the ambient sphere, and this relation
holds in every three-dimensional subspace. Myroshnychenko's
Theorem~1.3 \cite{Myroshnychenko2017} with subspace dimension
three gives a single ambient sign and a single linear term.
The asserted relation follows by support uniqueness.
\end{proof}

\section{Third Fourier magnitudes and stability}\label{sec:polynomial}

\subsection{Nondegeneracy of the polarized data}
For a real continuous sphere function \(h\), define its linear
projection by
\[
 \ell_h(u)=3u\cdot\int_{\Sph} v h(v)\,d\sigma(v).
\]
This is a projection onto the restrictions of linear forms
because \(\int vv^{\mathsf T}\,d\sigma(v)=I/3\) by rotational
symmetry and the trace. For real \(p,q\) define
\begin{equation}\label{eq:B}
 \begin{aligned}
 B(p,q)
 &=\tfrac12(T_3p\,T_{-3}q+T_{-3}p\,T_3q)\\
 &=\operatorname{Re}(T_3p\,\overline{T_3q}).
 \end{aligned}
\end{equation}
This is a real bilinear form with values in the continuous
functions on the frame space.

\begin{lemma}\label{lem:nondegenerate}
If \(p,q\) are odd spherical polynomials and neither is a linear
restriction, there is a frame on which \(B(p,q)\ne0\).
\end{lemma}

\begin{proof}
Choose real homogeneous representatives \(P_j,Q_k\) of least
degree for \(p,q\), respectively. Odd homogeneous representatives
exist by taking the odd part of any polynomial representative
and multiplying its lower terms by powers of \(X\cdot X\).
The least degrees \(j,k\) are odd and at least three.
Neither representative vanishes identically on the complex
null cone. To see this for \(P_j\), divide by
\(\mathcal Q(X)=X\cdot X\), viewed as monic in \(X_3\).
The remainder is \(a(X_1,X_2)X_3+b(X_1,X_2)\).
If \(P_j\) vanishes on the cone, evaluation at the two roots
\(X_3=\pm i\sqrt{X_1^2+X_2^2}\) for every real nonzero pair
\((X_1,X_2)\) forces \(a=b=0\) by polynomial uniqueness.
Then the quotient is homogeneous of degree \(j-2\) by
homogeneous coefficient comparison and agrees with \(p\)
on the unit sphere, contradicting minimality. The same
argument applies to \(Q_k\).

The two univariate polynomials \(P_j(W(w)),Q_k(W(w))\) from
\eqref{eq:null} are consequently nonzero polynomials, since
homogeneity and continuity extend any vanishing on \(W(\C)\)
to the full null cone. Choose \(w\) outside their finite root
sets. The real and imaginary parts of \(W(w)\) are orthogonal
and have equal positive length. Thus a real rescaling writes
this null vector as \(X-iZ\) for real orthonormal \(X,Z\),
with \(P_j(X-iZ)Q_k(X-iZ)\ne0\).

Choose \(Y=Z\times X\) and put
\[
 X(b)=\tfrac12\bigl(b(X-iZ)+b^{-1}(X+iZ)\bigr),
 \qquad b\in\C\setminus\{0\}.
\]
For \(|b|=1\), the pair \((X(b),Y)\) is real orthonormal and
specifies a frame using its cross product. The coefficients
\(T_{\pm3}p(X(b),Y)\) extend as Laurent polynomials in \(b\)
by integrating \(P_j(X(b)\cos t+Y\sin t)e^{\mp3it}\).
The maximum exponent is at most \(j\). Reaching exponent \(j\)
requires the \(b(X-iZ)\cos t/2\) term in every factor.
The Fourier coefficient of \(\cos^j t\) at \(\pm3\) is
\(2^{-j}\binom{j}{(j-3)/2}\), so
\begin{equation}\label{eq:leading}
 [b^j]T_{\pm3}p(X(b),Y)
   =4^{-j}\binom{j}{(j-3)/2}P_j(X-iZ).
\end{equation}
The analogous formula with \(k,Q_k\) holds for \(q\).
Since both signs give the same leading expression, the
coefficient of \(b^{j+k}\) in \eqref{eq:B} is
\[
 4^{-j-k}\binom{j}{(j-3)/2}\binom{k}{(k-3)/2}
 P_j(X-iZ)Q_k(X-iZ)\ne0 .
\]
If \(B(p,q)\) vanished on the frame space, this Laurent
polynomial would vanish on the unit circle. Multiplying by
\(b^{j+k}\) yields a nonzero polynomial, which cannot vanish
on the entire unit circle.
\end{proof}

\subsection{Exact recovery and polynomial continuation}
The preceding lemma is a phase-retrieval statement about the
third mode. In a related linear result, Myroshnychenko, Ryabogin,
and Saroglou show that simultaneous vanishing of the second and
third modes on every great circle forces a continuous sphere
function to be affine
\cite[Theorem~1.4]{MyroshnychenkoRyaboginSaroglou2026}.
Their Theorem~1.2 also gives smooth constant-width examples with
threefold symmetric planar shadows. Here the polarized third-mode
data compare two odd functions whose third modes can both be
nonzero.

Suppose the corresponding shadows are congruent, allowing
either orientation. Assume one odd part has polynomial degree
at most an odd integer \(D\ge1\). The circle restrictions of
that part have no modes above \(D\). Invariance of the
magnitudes gives the same vanishing for the other odd part.
By Fourier uniqueness every circle restriction of the latter
is the sum of its odd modes of orders at most \(D\).
Multiplying by the radius to the power \(D\) makes its
homogeneous extension polynomial on each plane. In plane
coordinates \((a,b)\) the positive mode of order \(m\) becomes
\((a+ib)^m(a^2+b^2)^{(D-m)/2}\), and the negative mode
becomes its conjugate. The extension is defined to be zero
at zero, where these polynomials also vanish.
Every affine line lies in a linear subspace of dimension at
most two, so the extension is polynomial of degree at most
\(D\) on every affine line. Interpolation separately in
the three coordinates at \(0,1,\dots,D\) gives the analogue of
\eqref{eq:interpolation}, with the standard coordinate vectors,
the origin as base point, and the \(D+1\) nodes in each
coordinate. This identity holds for all real coordinates,
since the interpolation on every coordinate line is exact
on the whole line. Comparing the homogeneous components under
positive dilation then forces every nonzero term to have total
degree \(D\). Both odd parts are therefore spherical polynomials.

Put \(p=f-\ell_{h_K}\) and \(q=g-\ell_{h_L}\). The third
coefficient annihilates the even parts and the linear
corrections. Polarization gives
\begin{equation}\label{eq:polarization}
 B(p+q,p-q)=|T_3h_K|^2-|T_3h_L|^2.
\end{equation}
The right side vanishes whenever the two third magnitudes
agree. Lemma~\ref{lem:nondegenerate}
implies that \(p+q\) or \(p-q\) is linear, hence zero since
\(\ell_p=\ell_q=0\). The means give \(e_K=e_L\) by
Lemma~\ref{lem:mean}. Restoring the linear terms proves
part~(1) of Theorem~\ref{thm:polynomial}. In the case of congruence
and one polynomial odd part, polynomial continuation supplies
the second polynomial and congruence supplies \(\delta(K,L)=0\).
Conversely, \(L=a+\epsilon K\) gives identical circle means and
third magnitudes.

\subsection{The uniform estimate at fixed degree}
Let \(E_D\) be the even spherical polynomials of degree at
most \(D\), and \(O_D\) the odd ones of degree at most \(D\)
with zero linear projection. Define
\begin{equation}\label{eq:constants}
\begin{aligned}
 \mu_D&=\min_{\substack{e\in E_D\\\norm e=1}}\norm{Ae},\\
 \eta_D&=\min_{\substack{r,s\in O_D\\\norm r=\norm s=1}}\norm{B(r,s)} .
\end{aligned}
\end{equation}
The suprema in these norms are over the sphere for sphere
functions and over the frame space for frame data.
The domains of the minima are compact unit spheres or
products of unit spheres in finite-dimensional spaces.
They are nonempty for \(D\ge3\), since \(E_D\) contains the
constant functions and the linear projection of a nonlinear
odd cubic can be subtracted to give a nonzero element of
\(O_D\). The integral defining \(T_m\) yields
\(\norm{T_mh}\le\norm h\). This proves continuity of \(A\)
and, using both factors in \eqref{eq:B}, continuity of \(B\).
If the first minimum were zero, its minimizer would be an
even function with zero circle means, contrary to
Lemma~\ref{lem:mean} and the normalization. If the second
were zero, Lemma~\ref{lem:nondegenerate} would force one
of the minimizing pair to be linear. Its linear projection
would then be itself, contrary to its normalization in
\(O_D\). Thus both minima are strictly positive.

With \(p,q\) as above, let
\[
 \delta=\max\bigl\{\norm{A(h_K-h_L)},\
                  \norm{|T_3h_K|-|T_3h_L|}\bigr\}.
\]
The even-part difference has norm at most \(\delta/\mu_D\).
Equation \eqref{eq:polarization}, bilinearity, and
\(\norm{T_3p}\le\norm p,\ \norm{T_3q}\le\norm q\)
give the following estimate. The lower bound uses the normalized
pair \(p+q,p-q\) in \eqref{eq:constants} when both are
nonzero. The upper bound factors the difference of squares
pointwise. The difference of magnitudes is bounded by
\(\delta\) and their sum by \(\norm p+\norm q\).
\begin{align*}
 \eta_D\norm{p+q}\norm{p-q}
 &\le\delta(\norm p+\norm q)\\
 &\le 2\delta\max\{\norm{p+q},\norm{p-q}\}.
\end{align*}
The last inequality follows by expressing \(2p\) and \(2q\)
as sums and differences of \(p+q\) and \(p-q\).
If the maximum is positive, dividing by it bounds the smaller
norm by \(2\delta/\eta_D\). If the maximum is zero the same
bound holds immediately. Choose the minimizing sign
\(\epsilon\) and the vector giving the linear correction
\(\ell_{h_L}-\epsilon\ell_{h_K}\). The distance identity
\eqref{eq:hausdorff} bounds the spatial error by
\((\mu_D^{-1}+2\eta_D^{-1})\delta\).

For any plane and any planar isometry, the differences of
means and of third magnitudes are bounded by the sup norm
of the support residual. This follows from invariance under
the isometry, the reverse triangle inequality for magnitudes,
and the integral bound for \(T_m\).
Taking the infimum over planar isometries and the supremum
over planes gives \(\delta\le\Delta_{\OO}(K,L)\). This proves
part~(2) with \(C_D=\mu_D^{-1}+2\eta_D^{-1}\).

The spatial distance also bounds both choices of planar
distance from above. For each \(a,\epsilon\), projection is
1-Lipschitz and sends \(a+\epsilon K\) to
\(\operatorname{proj}_P a+\epsilon(K|P)\). The restriction
of multiplication by \(\epsilon\) to a plane is the identity
or a half-turn, hence is allowed in both matching groups.
Consequently the planar discrepancy for every \(P\) is at
most \(d_H(L,a+\epsilon K)\). The supremum over \(P\) and
then the infimum over \(a,\epsilon\) give
\[
 \delta(K,L)\le\Delta_{\OO}(K,L)\le\Delta_{\SO}(K,L)
       \le d_\pm(K,L).
\]
Together with \eqref{eq:stability}, this compares the three
discrepancies with the spatial distance uniformly on the
bounded-degree class.

\subsection{Comparison with earlier stability estimates}
Golubyatnikov's Theorem~1 \cite{GolubyatnikovStability1992}
uses a reference body \(K\) whose planar shadows have no
nontrivial rotational symmetry modulo translation. It further
requires either that all those shadows have nonconstant width
or that their boundary curvatures have a common positive
lower bound. With \(d=\operatorname{diam}K\), a directly
matched planar error less than \(d\varepsilon\) in Hausdorff
distance implies \(d_\pm(K,L)\le C(K)d\varepsilon^{1/3}\)
for \(0<\varepsilon<\varepsilon_0(K)\). There is no degree bound
on the supports. His Theorem~2 extends the rate to higher
dimensions under a corresponding admissibility hypothesis on
the reference shadows. Chapter~2 of his monograph treats
direct planar congruence. Its Theorem~2.1.1 gives exact recovery
under the shadow asymmetry hypothesis discussed above. Sections
2.2 and 2.4 address relaxation of asymmetry and stability,
respectively \cite{Golubyatnikov2000}. The estimate
\eqref{eq:stability} imposes a degree bound on each support
function, allows rotational symmetries and planar motions of
either orientation, and is linear in the discrepancy in the
circle means and third magnitudes. The proof establishes
uniformity over the fixed polynomial space. It leaves the
dependence on degree unquantified.

For arbitrary three-dimensional bodies, a quantitative
question is what rate can be obtained from \(\Delta_{\SO}\) on
bounded classes. For \(\Delta_{\OO}\), no uniform modulus
approaching zero is possible even on the bounded family
obtained from one of Zhang's pairs
\cite[Theorem~1.4]{Zhang2018}. In dimension three that pair has
\(\Delta_{\OO}(K,L)=0\) and \(d_\pm(K,L)>0\). The latter
inequality follows because translations for which the
Hausdorff error stays bounded are themselves bounded, and
neither sign gives exact equality. For \(t>0\), let \(L_t\)
be the Minkowski sum of \(L\) and the ball of radius \(t\)
centered at the origin. Each exact planar match for \(L\)
is now accurate to \(t\), and the circle means differ
by \(t\). Hence \(\Delta_{\OO}(K,L_t)=t\), whereas
\(d_\pm(K,L_t)\ge d_\pm(K,L)-t\).

\section*{Data and code availability}
This paper is a theoretical mathematical proof; symbolic verification checks for the auxiliary polynomial identities are documented in the manuscript.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}